\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\newcommand{\F}{\mathbb F}
\newcommand{\gm}{\mathbb G_m}
\newcommand{\nr}{\mathrm{nr}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Dih}{\mathcal G}
\title[A fixed curve and integral cycles]{A fixed curve and dihedral restriction for integral cycles on powers of a supersingular fourfold}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={A fixed curve and dihedral restriction for integral cycles on powers of a supersingular fourfold}}
\begin{document}
\begin{abstract}
For a supersingular fourfold with an exceptional order-nine
Frobenius lattice we construct a smooth pointed curve over the
cubic extension, with a map to the square of the fourfold. Degrees
on the cube of this curve detect the remaining six-position cycle
condition. The degree ideal at three is either the unit ideal or
the ideal generated by three. The extension degree is minimal
for detection by products on proper blocks of positions.
Four maps from the same curve suffice to measure the residual
cycle images in every tensor length, allowing a scalar elliptic
factor in odd length. We identify the ambient trace quotient with invariants
of a dihedral group scheme on a plane in characteristic three.
Under a one-cycle hypothesis a single larger group describes
all algebraic images. A mixed test in codimension two suffices for
integral Tate surjectivity on all powers under this hypothesis.
We calculate the mixed defect and give an obstruction to producing
the required class by equivariant Hodge lifts. The value of the
degree ideal remains open.
\end{abstract}
\maketitle
\enlargethispage{4pt}
\begingroup\small\tableofcontents\endgroup

\section{Introduction}
A failure of integral descent can be measured by the tensor
operations available on the image of the cycle map. For a
supersingular fourfold a previous reduction gives a test in
codimension six on its cube, and a subgroup of integers indexing
the surviving sign patterns of even length
\cite[Theorems 12.4 and 16.3]{base}. We identify a plane on which
the residual tensors act, recover a group scheme from these
operations, and extend the subgroup to odd lengths using a single
elliptic curve. Odd lengths give a lower-codimension sufficient test
for the original problem and an exact test for a larger family.
They also isolate a possible parity obstruction.

There is a separate geometric way to read the six-position
obstruction. We construct a test curve over a cubic extension,
independently of the cycle to be tested. An intersection degree
on its cube discards every balanced word. This turns the
remaining question into one about divisibility of ordinary
intersection numbers. The construction distinguishes the field
of definition of the test curve from that of the unknown cycle.

The local comparison we use is the exact restriction of states in
categorical arithmetic tensor geometry \cite[\S1]{cat}. The tensor
category here is obtained by a trace quotient in the sense of
\cite[\S2]{eo}. Its permitted maps retain the cycle image. Forgetting
this information gives the same ordinary matrix in every case.
Our comparison requires neither a classification of asymptotic
characters nor a realization of all abstract subcategories by
varieties.

\subsection{The normalized lattice and the two cycle tests}
Let $K$ be a finite field of square size $Q$ and characteristic
$p\ne3$. Write $R=\Z_3$, $k=\overline{\F}_3$ and $\Gamma=\langle s\rangle$
of order nine. Let $A/K$ be a supersingular abelian fourfold
such that on $E=H^1_{\mathrm{\acute et}}(A_{\bar K},R)$ geometric
Frobenius divided by $\sqrt Q$ acts by $s$ with basis and relations
\[
 e,se,\ldots,s^5e,u,su,\qquad
 (s^6+s^3+1)e=0,\qquad (s^2+s+1)u=(s-1)e .
\]
This is the exceptional type of \cite[\S8]{base}.
Let $B/K$ be a supersingular elliptic curve with geometric Frobenius
$\sqrt Q$ on $H=H^1_{\mathrm{\acute et}}(B_{\bar K},R)$. We
work with a fixed such $B$. On even words the normalization
incorporates the Tate twist by half the length.
For $X/K$ write $T_c(X)$ for surjectivity of
\[
 \mathrm{CH}^c(X)\otimes R\longrightarrow
 H^{2c}_{\mathrm{\acute et}}(X_{\bar K},R(c))^{\Gal(\bar K/K)} .
\]
An algebraic class belongs to this image. Purity in given
positions means that all other K\"unneth components are zero.

Fix a perfect invariant symmetric form $P$ on $E$ and its inverse
tensor $C$. Fix a split equivariant inclusion $i:E\to E^{\otimes2}$
and put $t=(i\otimes 1)C$. Existence and the unit norm of $t$ for
$P^{\otimes3}$ are proved in \cite[\S9, Lemma 11.1 and Theorem 12.1]{base}.
We use the following two precise conditions.
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item The one-cycle class on $A^2$ dual to $P$ in bidegree $(7,7)$
is algebraic as a pure class.
\item The tensor $t\otimes t$ is algebraic in the six separate
degree-one positions on $A^6$ as a pure class.
\end{enumerate}
We keep (P1) explicit throughout. The geometric generation
argument of Chen \cite[Theorem 8.1, \S8.3]{chen}, together with
the divisor theorem of OpenAI \cite[Theorem 1.1]{oa}, gives
(P1) as explained in \cite[Corollary 11.6 and \S14]{base}.
The class dual to $P$ is a one-cycle on an eightfold. The
surface argument pushes forward invariant divisors to such
one-cycles. It does not supply the codimension-three cycle
required by (P2). Neither this application of the divisor theorem
nor (P1) enters the degree test in Theorem~\ref{fixedcurve}.

\subsection{Main results}
For $q\ge1$ let $L_q=(E^{\otimes q})^\Gamma$. Reduce its
$P^{\otimes q}$ pairing modulo three, extend to $k$ and
divide by the radical. Call the resulting space $V_q$.
In even length, let $\Acal_q$ be the image in $V_q$ of
algebraic pure words on $A^q$, taking the $k$-span. In odd
length use algebraic pure words on $A^q\times B$ and apply
every $R$-linear coordinate functional on $H$ to the last
position before taking images. Put $V_0=\Acal_0=k$.

On a plane $V$ over $k$ choose a basis $x,y$ with
$(x,x)=(y,y)=0$, $(x,y)=1$. Let $r$ interchange $x$ and $y$.
For $d\ge0$ put
\[
 \Dih_d=T_d'\rtimes \langle r\rangle,\qquad
 T_d'=\begin{cases}\mu_{3d}&d>0,\\ \gm&d=0,\end{cases}
 \qquad z\cdot (x,y)=(zx,z^{-1}y).
\]
These are group schemes. In particular $\mu_3$ imposes a
weight condition even though its only geometric point is $1$.

\begin{introtheorem}[The plane and its stabilizer]\label{plane}
There are identifications compatible with ordinary permutations,
pair insertion, contraction and tensor products
\[
              V_q=(V^{\otimes q})^{\Dih_1}.
\]
Under \textup{(P1)} a unique $h\ge0$ satisfies
\[
       \Acal_q=(V^{\otimes q})^{\Dih_h}\qquad(q\ge0).
\]
The pointwise stabilizer scheme of all $\Acal_q$ in
$\mathrm{GL}(V)$ is $\Dih_h$. If $h>0$, the first length where
$\Acal_q$ differs from $(V^{\otimes q})^{\Dih_0}$ is $3h$.
\prooflink{classify}
\end{introtheorem}

To phrase the next test, take the additive category generated by
$V$ with maps from $V^{\otimes a}$ to $V^{\otimes b}$ given,
by the form, by $\Acal_{a+b}$. Allow images of idempotents.
For an object $U$, define $s_0(U)$ as the largest $l$ for which
the coevaluation $\one\to U\otimes U^\vee$ restricts by maps
at the two sites to $\sum_{i=1}^l e_i\otimes e_i$ on two copies
of $\one^{\oplus l}$. Here $e_i$ are the summand inclusions
and the zero target is allowed. For $b>0$ set
$W_b=\langle x^{\otimes b},y^{\otimes b}\rangle$.
These are objects by the projections below.

\begin{introtheorem}[One exact comparison]\label{test}
Assume \textup{(P1)}. With $h$ as in Theorem~\ref{plane},
\[
 s_0(W_b\otimes W_b)=
 \begin{cases}
 2&2b\in3h\Z,\\
 1&2b\notin3h\Z .
 \end{cases}
\]
In particular the following are equivalent.
\[
 \begin{aligned}
 &T_c(A_L^n)\text{ for every }n\ge1,\ c\ge0,\ [L:K]<\infty\\
 &\quad\Longleftrightarrow\quad\textup{(P2)}
 \quad\Longleftrightarrow\quad h\in\{1,2\}
 \quad\Longleftrightarrow\quad s_0(W_3\otimes W_3)=2 .
 \end{aligned}
\]
The same ordinary coevaluation has matrix rank four for every $h$.
\prooflink{exact}
\end{introtheorem}

Corollary~\ref{density} recovers the same criterion from the leading
coefficient of the exact diagonal sizes. The exponential rate is
always two. The mixed test takes place on a variety of dimension thirteen.
For $X=A^3\times B$ put $e_-=\prod_{j=1}^4\big((1-[-1]_j^*)/2\big)$,
where inversion acts on the indicated factor. For a smooth projective
variety $Y/K$ let $U_a(Y)$ be
$H^3_{\nr}(K(Y)/K,\mu_{3^a}^{\otimes2})$ for $a\ge1$,
using divisorial residues on $Y$. Write $+$ for invariants under
simultaneous inversion on an abelian variety.

\begin{introtheorem}[A mixed codimension-two test]\label{mix}
There is an integer $e'\in\{0,1,2\}$ such that
\[
 \dim_{\F_3}e_-U_a(X)=2e'\quad(a\ge1),\qquad
              e'=0\ \Longrightarrow\ \textup{(P2)} .
\]
Under \textup{(P1)}, for $m,n\ge0$ with $4n+m\ge2$,
\[
 \dim_{\F_3} U_a(A^n\times B^m)^+
              =2me'\binom n3 .
\]
In this case the following are equivalent.
\[
 \begin{aligned}
 e'=0&\quad\Longleftrightarrow\quad h=1\\
 &\quad\Longleftrightarrow\quad
 T_c(A_L^n\times B_L^m)\text{ for all }n,m,c\ge0,\ [L:K]<\infty .
 \end{aligned}
\]
All groups in the dimension formulas are killed by three.
\prooflink{mixed}
\end{introtheorem}

Thus $h=2$ is the only possibility under (P1) in which the
pure powers satisfy integral surjectivity and the mixed test
fails. We do not assert that this possibility occurs.

Theorem~\ref{four} tests the mixed condition by restricting a
codimension-two cycle to a product of four elliptic curves. Theorems
\ref{hodge} and \ref{oddh} exclude the desired residue from a family
of equivariant Hodge lifts, even with an arbitrary effective
weight-one auxiliary. Theorem~\ref{split} gives the sharp dimension
cost of transporting an invariant by a homomorphism.

Write $K_3/K$ for the cubic extension. All degrees on varieties
over $K_3$ are taken over $K_3$. For a map $f:C_0\to (A^2)_{K_3}$
from a smooth projective geometrically connected curve, let
$I_f\subset R$ be generated by the integers
\[
    \deg\big((f^{\times3})^* Z_{K_3}\big),
    \qquad Z\in\mathrm{CH}^3(A^6).
\]
Pullback is the Chow pullback between smooth varieties.

\begin{introtheorem}[A fixed curve over the cubic extension]\label{fixedcurve}
There exists such an $f$, with $C_0(K_3)\ne\varnothing$, for which
\[
 I_f=
 \begin{cases}
 R &\text{if \textup{(P2)} holds},\\
 3R&\text{otherwise}.
 \end{cases}
\]
The degree functional modulo three vanishes on all pair matchings
and is nonzero on $t\otimes t$. No linear combination of product
tests on proper blocks defined over extensions of degree prime
to three has these two properties.
\prooflink{curves}
\end{introtheorem}

Theorem~\ref{allcurves} measures all the dimensions in
Corollary~\ref{density} using four maps from this same curve
independent of the length. Corollary~\ref{surfcube} gives a
version of the degree test on $A^3$ under (P1).
Theorem~\ref{idealprofile} computes what is measured by
powers of $f$ alone.

\section{Proof strategy and dependencies}
The plane is obtained by first reducing the underlying modules,
then keeping precisely the summands seen by trace. To identify
the algebraic subspaces we use the ability to contract two
elliptic positions, which allows the signs in odd and even
lengths to be compared. The odd cohomology branch uses finite coefficients. The last row gives the fixed curve test independently of (P1).
\begin{center}
\begin{tikzpicture}[a/.style={draw,rounded corners=2pt,align=center,font=\small,text width=38mm,minimum height=10mm},p/.style={a,thick,fill=black!6},e/.style={a,draw=citeblue,dashed},arr/.style={-Stealth}]
\node[e] (ext) at (0,0) {Lattices \cite[\S\S11--12]{base}\\Trace ideal \cite{eo}};
\node[a] (red) at (5,0) {Plane lemma \ref{fiber}};
\node[a] (con) at (10,0) {Weight lines \ref{lines}};
\node[e] (cy) at (0,-1.65) {Tate \cite{tate}\\Transfers \cite[Thm.~E]{prime}};
\node[a] (cl) at (5,-1.65) {Closure \ref{operations}\\under (P1)};
\node[p] (a) at (10,-1.65) {Theorem \ref{plane}};
\node[e] (geo) at (0,-3.3) {Cycle tests\\\cite[Thms.~11.3, 12.1]{base}};
\node[p] (b) at (5,-3.3) {Theorem \ref{test}};
\node[a] (tr) at (10,-3.3) {Triple criterion \ref{triple}};
\node[e] (ur) at (0,-4.95) {Finite coefficients\\\cite[Prop.~9.7]{base}};
\node[a] (sh) at (5,-4.95) {Odd part \ref{odd}};
\node[p] (c) at (10,-4.95) {Theorem \ref{mix}};
\node[a] (density) at (5,-6.5) {Density \ref{density}};
\draw[arr] (b.south west) -- ++(-.38,-.30) |- (density.west);
\foreach \i/\j in {ext/red,red/con,cy/cl,cl/a,con/a,geo/b,a/b,a/tr,ur/sh,sh/c,tr/c} \draw[arr] (\i)--(\j);

\draw[arr] (red.south)--(cl.north);
\draw[arr] (b.south east)--(c.north west);
\node[e] (ct) at (0,-8.05){Cycle test \cite[Thm.~12.1]{base}\\Transfers \cite[Thm.~E]{prime}};
\node[a] (cc) at (5,-8.05){Cubic extension\\Lemma~\ref{coord}};
\node[p] (fc) at (10,-8.05){Fixed curve\\Theorem~\ref{fixedcurve}};
\draw[arr] (ct)--(cc); \draw[arr] (cc)--(fc);
\end{tikzpicture}
\end{center}
Dashed boxes denote external inputs and shaded boxes main
results. The lattice statements of \cite{base} and the prime-order
theorem of \cite{prime} are used as preprint results. The
implication from $e'=0$ to (P2) uses the triple calculation
and transfers directly, before any application of (P1).
Theorem~\ref{fixedcurve} uses the plane and weight lines from
the top row, the elliptic coordinate of Lemma~\ref{coord},
and the six-position functional of \cite[Theorem 12.1]{base}.
The only algebraicity needed to construct the tests themselves
is over $K_3$, where the normalized order divides three.

\section{The residual plane}\label{reduction}
We first compare two different radicals. For a tensor word, the
pairing in $V_q$ tests only integral invariant vectors. After
reducing the ambient module there may be more invariant vectors.
The proof below checks that the change produces no further loss.

\begin{lem}[A symmetric plane functor]\label{fiber}
Reduction modulo three followed by quotienting $k[\Gamma]$-modules
by negligible maps sends $E$ to the direct sum of a trivial line
and a line of order two. On the subcategory generated by these
objects there is a symmetric realization on vector spaces with a
reflection. Relative transfers from $\langle s^3\rangle$ have
zero image.
\end{lem}
\begin{proof}
A map $f$ is negligible if $\operatorname{tr}(gf)=0$ for
every reverse map $g$. These form a tensor ideal by partial
trace \cite[Lemma 2.3]{eo}. Write $J_j=k[z]/z^j$ with $s=1+z$
for $1\le j\le9$. Every finite module splits into such blocks.
On a block an endomorphism has trace $j$ times its constant
coefficient. A composite through a different block is a nonunit,
since otherwise the indecomposable target of the first map would
contain the original block as a direct summand. Thus precisely the
blocks of length prime to three survive, each with scalar
endomorphisms and zero maps to every other surviving block.
An induced module from $\langle s^3\rangle$ is a sum of blocks
$J_{3j}$, by $s^3-1=z^3$. A relative trace of a map $f$ factors
through induction by sending $v$ to $\sum_{j=0}^2s^j\otimes s^{-j}v$
and $s^j\otimes w$ to $s^jf(w)$. This proves the last assertion.

The relations on $E$ give $z^6e=0$, $z^2u=ze$ after reduction.
Hence $u$ generates $J_7$ and $zu-e$ generates the complementary
$J_1$. To compute $J_7^{\otimes2}$, use
\[
 0\longrightarrow J_7\longrightarrow J_9\longrightarrow J_2
 \longrightarrow0,\qquad
 0\longrightarrow J_2\longrightarrow J_9\longrightarrow J_7
 \longrightarrow0 .
\]
Tensoring the first sequence with $J_2$ gives a free middle
term of rank two, since the diagonal tensor product with a
regular module is free by changing $g\otimes v$ to
$g\otimes g^{-1}v$. The quotient $J_2^{\otimes2}$ is
$J_1\oplus J_3$ by its alternating and symmetric squares
(the orbit of the square of a cyclic generator spans the latter).
The kernel is $J_8\oplus J_6$, using two generators lifting a
basis modulo $z$. Tensoring the first sequence with $J_7$ now
gives a free middle term of rank seven and quotient
$J_8\oplus J_6$. Reducing the generators modulo $z$ and clearing
the extra five images gives
\[
             J_7^{\otimes2}=J_1\oplus J_3\oplus 5J_9 .
\]
In particular the image $D$ of $J_7$ has square the unit.
The form $P$ is still perfect in the quotient and pairs the
two distinct lines orthogonally. Its restriction
$D\otimes D\to\one$ is a symmetric isomorphism.
This identifies all even powers of $D$ with the unit, independent
of the order of cancellations. Indeed the flip on $D\otimes D$
is the identity by symmetry of the isomorphism, and naturality
with respect to $D\otimes D\to\one$ equates the two contractions
on $D^{\otimes3}$. Disjoint contractions commute. Thus sending
$D$ to the negative line for a reflection and $\one$ to its
positive line respects both associativity and symmetry.
Over $k$ we may rescale the two coordinates and then take
isotropic vectors $x,y$ interchanged by the reflection with
$(x,y)=1$.
\end{proof}

The extra integral condition on invariants cuts the plane down
further than reflection alone. For a word $w$ in $x,y$ let
$\bar w$ exchange the letters and let $b(w)$ be the number
of $x$'s minus the number of $y$'s. Write $[w]=w+\bar w$
for a nonempty word. These sums are unnormalized.

\begin{lem}[Weight lines]\label{lines}
The image of $L_q$ under Lemma~\ref{fiber}, taking the $k$-span,
has basis $[w]$ for $b(w)\in 3\Z$, with one representative
per complementary pair. Its induced pairing is nondegenerate.
\end{lem}
\begin{proof}
An integral endomorphism of $E$ acts by the same scalar on
both lines of the plane. Indeed $\operatorname{End}_\Gamma(E)$
is local with residue $\F_3$ by \cite[Theorem 9.2]{base}, and
the two actions on the surviving blocks give unital maps
to $k$ factoring through this residue. Thus an invariant pair,
identified with an endomorphism by $P$, acts through the line
$[xy]$. The tensor $C$ realizes that line. An invariant triple
lands on the line $[xxx]$. To see this, introduce the operator
\[
       Q_0=\tfrac12(1+\tau)-CP/8
\]
on a pair, where $\tau$ swaps the positions, $CP$ is the
rank-one operator $v\mapsto P(v)C$, and $8=P(C)$ is a
unit. Its complement is the sum of the trivial and alternating
parts. The latter is isomorphic to $U$ modulo relative transfers,
where $U\otimes E\simeq E$ modulo such transfers, by
\cite[Lemma 11.1]{base}. Neither has any relative invariants after
adjoining $E$, since $E^\Gamma=0$. Thus $Q_0$ on any two legs
fixes the image of the triple. On the plane it fixes $xx,yy$
and kills $xy,yx$, since $8=2$ in $k$. This forces all three
letters equal and reflection equates their coefficients.
The tensor $t$ has unit norm and hence realizes the line.

Modulo relative transfers every integral invariant word is
a sum of products of invariant pairs and triples by
\cite[Lemma 13.2]{base}. Each term therefore has weights divisible
by three. Conversely a word of such weight splits into opposite
pairs and constant triples, by first canceling opposite letters.
Tensor the corresponding pair and triple sums. For each
$j>1$ apply $Q_0$ on positions $1,j$ if the desired letters
agree and $1-Q_0$ otherwise. These integral operators keep exactly
the word and its complement in the plane. All terms in the
unprojected expansion have coefficient one after rescaling the
initial generators. Thus every listed line occurs. Different
lines are orthogonal and each $[w]$ has square two, because
pairing exchanges the letters. It follows also that the kernel
of the map from $L_q\otimes_R k$ is exactly the radical of the
integral pairing reduced to $k$.
\end{proof}

In the group scheme $\mu_m$ the weight $j$ character is trivial
precisely when $m\mid j$. Indeed $1,z,\ldots,z^{m-1}$ are a
basis of $k[z]/(z^m-1)$ even for $3\mid m$. Lemma~\ref{lines}
therefore proves the first assertion of Theorem~\ref{plane}.
In length zero both sides are the ground field.

\section{The algebraic tensor operations}\label{classify}
The use of an elliptic curve in odd length permits us to
multiply any two words. This operation is important because
closure on the even part alone cannot compare odd tensor weights.

\begin{lem}[Closure under the local operations]\label{operations}
Assume \textup{(P1)}. The spaces $\Acal_q$ contain the pair
$[xy]$ and are closed under ordinary permutations, tensor
products, pair insertion and contraction by the plane form.
\end{lem}
\begin{proof}
The tensor $C$ is a divisor on $A^2$ with coefficients in $R$.
Indeed Tate's theorem \cite[Main Theorem]{tate} identifies the
mixed divisor group with the equivariant homomorphisms into
the dual, via the Poincar\'e bundle. The same argument works
for $B$, with all endomorphisms of $H$ available since Frobenius
is scalar. In particular, if a word in odd length has coefficient
$u$ on one basis vector of $H$, the pure tensor $u\otimes v$
is algebraic for every $v\in H$. Apply the endomorphism projecting
to that coordinate and sending its basis vector to $v$. An
$R$-linear combination of pullbacks acts as prescribed on the
degree-one component and preserves purity. External products now
give tensor products when at most one length is odd. For two odd
lengths choose a symplectic basis of $H$ for cup product, place one
basis vector on each elliptic position, pull back by the diagonal
of $B$ and integrate. The resulting coefficient is the desired
product up to an invertible sign. No inverse elliptic polarization
of nonunit degree is used.

Permuting two cohomology positions gives the ordinary permutation
up to the Koszul sign, which is absorbed in the coefficient.
Insert $C$ by exterior product. Contract two positions by cupping
with the class of (P1) on those factors and integrating over them.
Each operation carries pure inputs to pure outputs. Lemma~\ref{fiber}
carries these operations to the corresponding ones on the plane.
\end{proof}

We can now recover the group directly from the weight lines.
The same proof applies to any family of subspaces with the
closure properties of Lemma~\ref{operations}, without assuming
that it came from cycles.

\begin{proof}[Proof of the remaining assertions of Theorem~\ref{plane}]
On the plane the operators $Q_0$ from the proof of
Lemma~\ref{lines} are diagonal in the word basis. By
Lemma~\ref{operations}, $\Acal_q$ is stable under all of them.
The products of the equality and inequality projections joining
position one to all other positions split $\Acal_q$ into some
of the lines $k[w]$. This argument works on the quotient and
does not need commutation before passing to it.

Appending an opposite pair and projecting onto either relative
orientation preserves occurrence of a line. Conversely contracting
an opposite pair sends $[w]$ to the shortened word sum, with
coefficient one, or to two for the last pair. Permutations allow
arbitrary placement. Hence occurrence depends only on the signed
weight, up to reversal. The set of weights contains zero and
is closed under negation. It is closed under addition because
$[w]\otimes[v]=[wv]+[w\bar v]$ and one equality or inequality
projection on a cross pair selects the desired summand.
The empty word supplies the identity. The weight set is therefore
$3h\Z$ for a unique $h\ge0$. Every word of each allowed weight
occurs by deletion and reinsertion of opposite pairs. This proves
the invariant formula, including the first length of difference
for $h>0$.

The tensor $[xy]$ forces the stabilizer to lie in the isometry
group of the split plane. Over any commutative $k$-algebra an
isometry with columns $(a,c)$ and $(b,d)$ satisfies
$ac=bd=0$ and $ad+bc=1$. Thus $ad,bc$ are complementary
idempotents and the matrix is diagonal or antidiagonal on
the respective pieces. The reflection is already in the stabilizer.
In the diagonal component the condition coming from
$[x^{3h}]$ when $h>0$ is precisely $z^{3h}=1$.
When $h=0$ all allowed weights vanish. Conversely each such
matrix fixes all the listed sums. This proves the group scheme
assertion and completes Theorem~\ref{plane}.
\end{proof}

For comparison with the even subgroup in
\cite[Proposition 16.2]{base}, its unit of weight is six.
In that notation the subgroup is therefore
$\{j\in\Z:2j\in h\Z\}$. In particular the even words cannot
distinguish the groups with parameters one and two.

\section{An exact restriction detecting the even obstruction}\label{exact}
The category in the introduction uses tensor products and
composition of the maps supplied by the algebraic words.
Composition is contraction and identities are pair insertions.
By Theorem~\ref{plane}, the maps between tensor powers are exactly
the $\Dih_h$-equivariant maps. Passing to the image of an
idempotent preserves this description by composing with its
inclusion and projection. This observation does not require
a lifting theorem for idempotents in Chow groups.

\begin{proof}[Proof of Theorem~\ref{test}]
The product of the equality projections on positions $1,j$
for $2\le j\le b$ projects onto $W_b$. Its restriction of the
form is perfect, pairing $x^{\otimes b}$ with $y^{\otimes b}$.
In $U=W_b\otimes W_b$ the invariant space always contains
$[x^b y^b]$, where powers stand for repeated letters.
It also contains $[x^{2b}]$ precisely if $2b\in3h\Z$.
These are all the candidates by the four word basis. They
are orthogonal of norm two. A two-site restriction of the
coevaluation is a matrix of pairings between invariant covectors
and invariant vectors. Its rank is bounded by the dimension
of the invariant space, and the displayed basis and its dual
attain the bound. This proves the claimed formula. In ordinary
vector spaces the identity of $U$ always has rank four.

It remains to verify the passage from the trace quotient back
to integral cycles. In length six the eleven lines of
Lemma~\ref{lines} consist of ten balanced lines and
$[x^6]$. Matchings of invariant pairs span the balanced
part. Indeed one may join opposite letters and project to a
chosen orientation, and all such projections expand into
pair diagrams. By \cite[Theorem 12.1 and Corollary 12.2]{base}
the obstruction is detected by a functional on the space of
invariants modulo cubic transfer. In the notation of that result
it is
\[
                  Z\longmapsto \operatorname{tr}((Q_1-Q_U)Z)
                     \pmod 3
\]
after identifying six positions with endomorphisms of three
positions via $P$. Here $Q_1$ and $Q_U$ are the complementary
projections on the residual trivial and rank-seven summands
outside the three copies of $E$. This functional factors through
$V_6$ since pairing with an invariant tensor kills the radical.
It vanishes on matchings and evaluates to the unit norm of $t$
on $t\otimes t$. It thus detects exactly the coefficient of
$[x^6]$. Nonzero evaluation on the $k$-span occurs precisely
when some original algebraic tensor has nonzero evaluation,
by linearity. The cited corollary shows that this gives (P2)
integrally, including the missing radical direction.
By Theorem~\ref{plane}, this occurs if and only if $6\in3h\Z$,
which means $h=1$ or $h=2$. Finally \cite[Theorem 11.3]{base}
identifies (P2) under (P1) with surjectivity on all powers over
all finite extensions. This proves Theorem~\ref{test}.
\end{proof}

\subsection{What exact rates lose}
Exact restriction in the plane category gives a second way to
read the comparison. It also shows which part of the answer is
lost by keeping only an exponential rate. In this subsection the
dimensions and counting formulas are integers, and all limits
are in the real numbers.

\begin{cor}[Recovery and a density gap]\label{density}
Assume \textup{(P1)}. For $q\ge1$ put
$u_q=s_0(V^{\otimes q})$. Equivalently, this is the largest
neutral diagonal obtainable from the $q$th power of the
coevaluation of $V$, regrouped at its two sites. Then
\[
     u_q=\frac12\sum_{\substack{0\le j\le q\\q-2j\in3h\Z}}
                                  \binom qj .
\]
The sequence determines $h$. All models have the same even
exponential rate, whereas the normalized limit is
\[
 \lim_{l\to\infty}u_{2l}^{1/(2l)}=2,\qquad
 \lim_{l\to\infty}\frac{u_{2l}}{4^l}=
 \begin{cases}
  \gcd(2,h)/(6h)&h>0,\\
  0&h=0.
 \end{cases}
\]
Condition \textup{(P2)} holds exactly when the second limit is
$1/6$. Otherwise that limit is at most $1/12$.
\end{cor}
\begin{proof}
In the word basis the allowed sums $[w]$ give orthogonal
vectors of nonzero norm. The same evaluation matrix argument
as in Theorem~\ref{test} identifies the maximum diagonal size
with their number. Counting the letters $y$ gives the formula.
The first term at which it exceeds the balanced count
$\frac12\binom{q}{q/2}$, interpreted as zero for odd $q$,
is $q=3h$ if $h>0$. If there is no such term then $h=0$.
For example $u_3$ is one for $h=1$ and zero otherwise.
The value $u_6$ equals eleven for $h=1,2$ and ten otherwise.

In even degree the balanced count is asymptotic to
$4^l/(2\sqrt{\pi l})$ by Stirling's formula. Together with
$u_{2l}\le 4^l$ this gives the rate and also the normalized
limit for $h=0$. If $h>0$, set $m=3h/\gcd(2,h)$.
The allowed indices now satisfy $j\equiv l\bmod m$.
For a complex primitive $m$th root $\zeta$ the finite geometric
sum detecting that congruence gives
\[
 \frac{u_{2l}}{4^l}=
  \frac1{2m}\sum_{i=0}^{m-1}
        \zeta^{-il}\left(\frac{1+\zeta^i}{2}\right)^{2l}.
\]
Only $i=0$ survives in the limit. The smallest possible $m$
is three, attained precisely for $h=1,2$. All other positive
values of $m$ are at least six. Theorem~\ref{test} now gives
the final assertion.
\end{proof}

\subsection{What the local comparison distinguishes}
The two abstract examples $h=1$ and $h=3$ have identical plane
forms, identical equality projections and identical underlying
coevaluations. Their extraction sizes for $b=3$ are two and one.
Thus the ordinary arrays of this comparison alone cannot compute
the answer for the family of tensor categories. The categorical
calculation classifies the permitted maps. It does not prove that
both examples occur for abelian varieties. Testing only geometric
points of the stabilizer would also lose information, since
$\mu_3(k)=\mu_9(k)=\{1\}$.

\section{Odd length and unramified cohomology}\label{mixed}
The first odd length visible on the plane is three. A scalar
elliptic curve turns this into a question about cycles of
codimension two. We retain both integral layers in this step.

\subsection{The triple quotient}
For a $\Gamma$-lattice $M$ write
\[
 \mathcal R(M)=M^\Gamma/(1+s+s^2)M^{\langle s^3\rangle}.
\]
The quotient is killed by three. In a K\"unneth component of
even degree on a product of the given varieties, every discarded
transfer is algebraic. Indeed the product over the cubic extension
has normalized order dividing three, so \cite[Theorem E]{prime}
provides the invariant class there as a cycle. Pushforward gives
the stated transfer. This applies to any extension of degree
divisible by three for the same order reason, using the theorem
over that extension directly.

Let $M_3=\mathcal R(E^{\otimes3})$ and write $\bar H=H/3H$.
The algebraic pure $(1,1,1,1)$ words on $X$ determine a subspace
of $M_3\otimes_{\F_3}\bar H$ since $s$ acts trivially on $H$.
By the matrix action on $H$ used in Lemma~\ref{operations} it
is $D_3\otimes\bar H$ for a subspace $D_3\subset M_3$.
This use of elliptic endomorphisms requires no (P1).

\begin{lem}[Two layers of the triple]\label{triple}
The space $M_3$ has dimension two and pairing of rank one.
If $D_3$ maps nontrivially to the nondegenerate quotient,
then $D_3=M_3$. In particular
\[
                 e'=\dim_{\F_3}(M_3/D_3)
\]
is zero precisely when the entire pure $(1,1,1,1)$ component
is algebraic. This implies \textup{(P2)} without \textup{(P1)}.
Under \textup{(P1)} it is equivalent to $h=1$.
\end{lem}
\begin{proof}
In the category modulo relative transfers,
$M_3=\operatorname{Hom}_r(E,E^{\otimes2})$ by $P$, with the
subscript indicating this quotient. The decomposition
$E^{\otimes2}\simeq_r\one\oplus U\oplus E$ has no maps from
$E$ into the first two summands by \cite[Lemma 11.1 and the
following Hom calculation]{base}. The relative endomorphism
ring of $E$ is $\F_3[a]/(a^2)$ with $a$ skew-adjoint and trace
$8$ on the identity, by \cite[proof of Theorem 12.1]{base}.
Thus $M_3$ is the regular module, and applying $a$ in the
isolated position amounts to multiplication by $-a$.
The line it generates is the radical, by the trace pairing
against every reverse map and the perfect duality on tensor
words. Equivalently, the radical has dimension one by
Lemma~\ref{lines}, and multiplication by $a$ acts trivially
on the plane by Lemma~\ref{fiber} and the common residue
property. The space $D_3$ is stable under this operator
by the integral homomorphism theorem for $A$ \cite{tate}.
An element outside the radical generates the regular module,
which proves the first assertion.

All transfers are algebraic, so $D_3=M_3$ gives the entire
component with $R$ coefficients. In particular take $t$ paired
with either member of a symplectic basis of $H$, on separate
products. Contract the two elliptic factors by the diagonal
and integration as in Lemma~\ref{operations}. This gives
$t\otimes t$ up to sign. Finally $\Acal_3$ is nonzero exactly
when $D_3$ maps outside the radical, since extension of scalars
is faithful. The weight-three line in Theorem~\ref{plane}
occurs precisely for $h=1$.
\end{proof}

\subsection{The finite coefficient comparison}
Our use of unramified cohomology concerns a specified eigenspace
with finite coefficients. In particular the coefficient convention
is different from taking a quotient of a group with divisible
coefficients. For background on descent in codimension two
over finite fields see \cite[Theorem 6.8]{ctk}.

\begin{lem}[The odd component in four positions]\label{odd}
For each $a\ge1$ there is an isomorphism
\[
 e_-U_a(X)\simeq (M_3/D_3)\otimes_{\F_3}\bar H.
\]
\end{lem}
\begin{proof}
For a supersingular abelian variety $Y/K$ of dimension at least
two, \cite[Proposition 9.7]{base} identifies $U_a(Y)^+$ with the
$3^a$-torsion in the geometric invariant cycle cokernel in
codimension two. We recall why the comparison commutes with
the sign projectors. In the proof of that proposition the
finite-coefficient coniveau boundary identifies the plus group
with the kernel of the cycle map from symmetric codimension-two
cycles modulo $3^a$ to degree four with finite coefficients.
The preceding restriction from degree three vanishes on the
plus group there. The next identification is division by $3^a$
on the cycle lattice inside the torsion-free degree-four
cohomology. Both maps commute with automorphisms because
residues, cycle classes and this division commute with
pullback by automorphisms. Only this result with $3\ne p$
and $Y$ a product of supersingular varieties is used here.

The product of the four inversions is simultaneous inversion,
so $e_-$ lies in the plus part. Each individual inversion acts
as $(-1)^j$ in degree $j$ on its factor. Total degree four
with all degrees odd requires all four to equal one.
The projector acts integrally on cycles since two is a unit.
Consequently the projected cokernel is exactly the cokernel
for pure words. All transfers lie in the cycle image, so this
cokernel is killed by three. Its description in terms of
$D_3$ proves the lemma.
\end{proof}

\subsection{Products with arbitrarily many scalar factors}
We next count all the copies of this obstruction and prove
that their vanishing suffices in every degree.

\begin{proof}[Proof of Theorem~\ref{mix}]
Lemmas~\ref{triple} and \ref{odd} prove the first formula and
implication. For the rest assume (P1). Consider each
K\"unneth component of degree four on $A^n\times B^m$, grouped
by its total degree $j$ on the $B$ factors. In degree zero on
those factors the whole invariant space is algebraic by
\cite[Theorem 11.3]{base}, which needs only (P1) through
codimension two. For $j=2,4$ the assertion follows from
divisors. Indeed every pair of scalar positions gives every
tensor by the mixed divisor theorem, and degree two on a
single elliptic curve is generated by a point. For $j=2$
the other degree-two factor is an invariant divisor on $A^n$.
For $j=3$ there is no invariant in the single $E$ position.

If $j=1$, the remaining degree three is distributed as
$3$, $2+1$ or $1+1+1$. In the first two cases the relative
modules are $\bigwedge^3 E\simeq_r E$ and
$\bigwedge^2 E\otimes E\simeq_r U\otimes E\simeq_r E$,
by \cite[Lemma 11.1]{base}. They have zero relative
invariants. Transfers resolve both cases. The last case gives
one copy of the defect in Lemma~\ref{odd} for each choice of
three distinct $A$ positions and one $B$ position. Each is
isolated on cycles by applying the four negative projectors
in those positions, which already exhaust total degree four.
The individual image is exactly the one on $X$ by projection
and insertion of the origins in unused positions. Hence the
cokernel is a direct sum of $m\binom n3$ copies. The finite
comparison in Lemma~\ref{odd} gives the formula for $U_a^+$.

It remains to pass from the triple to higher degrees. Suppose
$e'=0$. By \cite[Lemma 13.2]{base}, modulo transfers an invariant
word in $E$ is a sum of products of invariant pairs and
invariant triples. Extra scalar positions simply tensor this
calculation with a free trivial lattice. Every triple can be
realized with one designated scalar leg by Lemma~\ref{triple}.
In an even total word the number of triples has the same parity
as the number of scalar legs. Pair off triples with each other,
contracting their designated legs by the elliptic pairing, and
if one triple remains use one of the prescribed scalar legs.
Unused scalar legs can be supplied in pairs. This realizes every
invariant multilinear word of even total length. The construction
uses the full two-dimensional triple quotient before passing
to its trace quotient.

For exterior degrees on a single $A$, write $d=i+3j$ with
$0\le i,j\le2$. The exterior product from $i$ blocks of size
one and $j$ blocks of size three is split by the signed shuffle
coproduct divided by $d!/(3!)^j$, a unit at three since $d<9$.
The size-three block is relatively isomorphic to $E$ by the
map $v\mapsto\iota_{P(v,-)}w$ for an algebraic invariant
four-class $w$ of unit square on $A$. The construction,
its inverse modulo transfers, and algebraicity of the forward
operation under (P1) are given in
\cite[Theorems 10.4 and 11.3]{base}. Thus one can lift a desired
invariant to the word using the inverse maps on lattices, realize
the word as a cycle, apply the forward maps and multiply along
diagonals. Errors factor through relative transfers and so are
algebraic. Elliptic exterior degrees two use a point directly.
This proves the mixed assertion over $K$. Extension of degree
prime to three preserves the same invariant lattice, and an
extension of degree divisible by three is covered by
\cite[Theorem E]{prime}. Conversely the mixed assertion includes
the four-position component on $X$. Lemma~\ref{triple} now
proves all the equivalences of Theorem~\ref{mix}.
\end{proof}

\section{Detection on elliptic curves and an obstruction to lifting}\label{ell}
The trace test on three letters has a geometric realization by
restriction. This gives a way of testing an individual proposed cycle
without computing its coordinates in the full lattice of invariants.
It also places a restriction on attempts to construct such a cycle
by specialization. Neither result in this section requires (P1).

\subsection{A coordinate on the ordinary quotient}
Let $D\subset E$ be generated over $R$ by $e,se,\ldots,s^5e$,
let $O=E/D$ and let $\pi:E\to O$ be the projection. We have
$O=R[s]/(s^2+s+1)$ with generator $\pi u$. Put
$v=(s-1)\pi u\bmod 3$, a nonzero element of $O/3O$.

\begin{lem}[The elliptic coordinate]\label{coord}
For $z_0\in L_q$ with $q\ge1$ the image
$\pi^{\otimes q}z_0\bmod 3$ belongs to $\F_3 v^{\otimes q}$.
In the plane description it is the projection of the residual
tensor to the tensor power of the positive reflection line, identified
with $kv$. In particular, for $q=3$ the image is nonzero exactly
when the trace class in $V_3$ is nonzero.
\end{lem}
\begin{proof}
Write $z=s-1$ on reduced modules. As in Lemma~\ref{fiber},
$E/3E$ splits as the length-seven string generated by $u$
and the trivial line generated by $zu-e$. The latter maps to $v$.
The kernel of $s^3-1=z^3$ on the long string is spanned by
$z^4u,z^5u,z^6u$. All three map to zero since $z^2O\subset 3O$.
In any term of the direct-sum decomposition of the tensor power
with a long string, project all positions except one such string
to $O/3O$. These positions are now fixed by $s^3$. The partially
projected invariant must therefore have the remaining string
coordinate in the kernel just computed. Its final projection is zero.
Only the product of trivial lines contributes. This projection is a
morphism to a trivial module before passage to the trace quotient,
so its coefficient is read on the positive lines of the plane.
On $[xxx]$ it gives $2((x+y)/2)^{\otimes3}$ before identifying the
target line with $kv$. This is nonzero, proving the last assertion.
\end{proof}

\begin{thm}[Restriction to a product of four elliptic curves]\label{four}
Let $C_3\hookrightarrow A$ be the elliptic subvariety for the
order-three factor of normalized Frobenius, and let
$j:C_3^3\times B\hookrightarrow X$ be the inclusion. Then
\[
 e'=0\quad\Longleftrightarrow\quad
 \exists\, Z\in\mathrm{CH}^2(X)\quad
 e_-j^*\operatorname{cl}(Z)\ne0
 \ \text{in }H^4_{\mathrm{\acute et}}
 ((C_3^3\times B)_{\bar K},\F_3(2)).
\]
In the affirmative case these projected images span a space of
dimension two over $\F_3$. Otherwise every such image is zero.
\end{thm}
\begin{proof}
Let $F_A$ be the $Q$-power Frobenius endomorphism. Take the image
of $F_A^6+Q^{3/2}F_A^3+Q^3$ on $A$. On rational first
cohomology the pullback is $Q^3\Phi_9(s)$, of rank two,
so the image is an elliptic subvariety over $K$. Indeed the
factorization through the image is a surjection followed by an
inclusion. On rational first cohomology these give an injection
and a surjection respectively, by the abelian quotient sequence
and invariance up to isogeny. The inclusion gives a surjection
also on integral first cohomology, by exactness on Tate modules
of the sequence with connected kernel $C_3$ and free quotient,
followed by duality. Its kernel is the saturated lattice $D$, since
this is the rational kernel intersected with $E$ in the displayed
basis. Hence its pullback is precisely $\pi$ after identifying
the quotient.

The four negative projectors commute with restriction and isolate
the four degree-one positions. Lemma~\ref{coord} identifies the
test on the first three of these with nonzero trace image, and
the last position is unchanged. By Lemma~\ref{triple} and the
full matrix action on the last position, the projected image is
either zero or $ \F_3v^{\otimes3}\otimes\bar H$, with the latter
case exactly $e'=0$. Testing ordinary cycles suffices because their
images span the reduction of the image with $R$ coefficients.
\end{proof}

The issue is extension from the small product to $X$. Algebraicity
of a class on the small product in isolation does not give an
extension. Even the nonzero test involves the image of restriction
from dimension thirteen.

\subsection{An obstruction for every equivariant Hodge model}
Consider a rational Hodge structure $T$ of weight one and types
$(1,0),(0,1)$ with a Hodge automorphism $s$ of characteristic
polynomial $\Phi_9\Phi_3$. Let $U$ be any rational Hodge structure
of the same allowed types, with trivial action of $s$. Suppose
$T$ is equipped at three with an $s$-stable lattice identified
equivariantly with $E$, and choose any lattice $U_R$ in $U\otimes\Q_3$.
Extend the rational space of invariant Hodge classes of type $(2,2)$
in $T^{\otimes3}\otimes U$ to $\Q_3$ and then intersect it with
$E^{\otimes3}\otimes U_R$. Denote the intersection by $I$.

\begin{thm}[Vanishing of the mixed residue]\label{hodge}
Every element of $I$ maps to zero under
$\pi^{\otimes3}\otimes1$ even before reduction modulo three.
In particular its image in $V_3\otimes_k(U_R\otimes_R k)$ is zero.
If the three signs of the holomorphic type at exponents $1,4,7$
are not all equal, the entire invariant rational Hodge space above
vanishes. When they are equal, the rational space can be nonzero.
\end{thm}
\begin{proof}
Fix a primitive ninth root $\xi$, and label each eigenline in
$T$ over $\Q(\xi)$ by the exponent of $\xi$. The sign is positive
on a line of type $(1,0)$ and negative on a line of type $(0,1)$.
Opposite exponents have opposite signs. The rational order-three
quotient retains just exponents $3,6$. In three such positions the
only invariant words are $(3,3,3)$ and $(6,6,6)$. Both already have
a Hodge index three, which the effective fourth position cannot
decrease. This proves the rational vanishing on the quotient.
After extension of scalars the target lattice is torsion-free,
so the integral assertion follows, and Lemma~\ref{coord} applies
coordinatewise in $U_R$.

For the stronger vanishing, a nonzero word projection of a rational
tensor must have every Galois conjugate nonzero. This applies to
the first three positions alone since the projector is defined
over $\Q(\xi)$ and is the identity on $U$. The eigenprojections
preserve Hodge types. If the signs at $1,4,7$ differ, multiplication
by four cycles these exponents and negation reverses the signs.
Thus after a choice of primitive root the positive set is one of
$S_1=\{1,2,3,4\}$ and $S_2=\{1,2,4,6\}$. Up to negation an
invariant triple has sum nine in representatives from one to eight.
For each unordered triple the following units multiply all three
entries into the indicated set modulo nine.
\[
\begin{array}{c|rrrrrrr}
 &117&126&135&144&225&234&333\\ \hline
 S_1&4&2&4&1&2&1&1\\
 S_2&4&1&2&1&2&5&2
\end{array}
\]
Thus some conjugate would have three holomorphic entries, which
is impossible. In the equal-sign case take $U$ to be the order-three
Hodge summand of $T$, now with the external action trivial. The
word $(1,5,3)$ together with exponent $6$ on this last summand
is invariant in the first three positions. In every conjugate the
first two entries have opposite types, as do the last two. The
Galois orbit of the corresponding tensor line spans a nonzero
rational subspace of type $(2,2)$ by descent.
\end{proof}

For example the Albanese fourfold of \cite[\S4]{alb} has the
first positive set. Theorem~\ref{hodge} also excludes all other
types from the nonzero test when the three positions are copies of
the same equivariant model. The argument does not exclude cycles
existing only in positive characteristic, or lifts lacking the
specified compatibility with $s$.

\begin{thm}[All odd lengths]\label{oddh}
For odd $q\ge1$, replace the three copies of $T$ in the definition
of $I$ by $q$ copies and use type $((q+1)/2,(q+1)/2)$.
The image in $V_q\otimes_k(U_R\otimes_R k)$ is zero.
For the positive set $S_1$ even the rational space vanishes for all
such $q$. For $S_2$ it can be nonzero exactly for odd $q\ge5$,
allowing a choice of $U$. In the equal-sign case the corresponding
range starts at three.
\end{thm}
\begin{proof}
After projection to the order-three quotient the difference between
the numbers of the two letters must be divisible by three for
invariance. The Hodge type with one extra weight-one position requires
that difference to be $1$ or $-1$. Thus the projection is zero.
For each pair of slots the operator $Q_0$ of Lemma~\ref{lines}
preserves the scalar-extended rational Hodge space. Indeed every
invariant bilinear form pairs only opposite exponents, and every
invariant pair tensor has type $(1,1)$. This holds after extension
to $\Q_3$ since taking invariant vectors solves rational linear
equations. The operator is integral and equivariant. Apply the same
argument after the products of $Q_0$ and $1-Q_0$ isolating a chosen
word line. Each $[w]$ projects to twice the tensor power of the same
nonzero positive vector. Lemma~\ref{coord} therefore forces each
coefficient to vanish separately.

For the rational assertion use the weight convention of
\cite[\S17]{base}. In a word in the first $q$ positions let
$r_i$ be the excess of $h_i$ over $-h_i$, where
$(h_1,h_2,h_3,h_4)=(1,4,7,6)$. A nonzero projection requires
\[
 r_1+4r_2+7r_3+6r_4\equiv0\pmod9.
\]
For $S_1$ set $\epsilon=-1$ and for $S_2$ set $\epsilon=1$.
Each conjugate under multiplication by four has to admit a
compensating last type. Thus for $j=1,2,3$,
\[
 \left|r_1+r_2+r_3-2r_j+\epsilon r_4\right|=1 .
\]
The first three counts differ by at most one, and their sum is
divisible by three. They must all equal some $r$, and the congruence
gives $r\equiv r_4\bmod3$. This excludes $|r-r_4|=1$ for $S_1$.
For $S_2$ take the word $(8,5,2,6,6)$, with $r=-1,r_4=2$.
Use the order-three Hodge summand as $U$ with external action trivial
and take exponent $3$ there. Multiplication by four leaves the
type counts fixed and negation reverses them, so every conjugate has
type $(3,3)$. The orbit gives a rational space by descent. The shorter
cases follow from Theorem~\ref{hodge} and the absence of invariant
single letters. The examples for both $S_2$ and the equal-sign case
extend by adjoining opposite pairs.
\end{proof}

\section{Sharp bounds for exterior transport}\label{transport}
The elliptic test constrains attempts to use an auxiliary abelian
variety. We extend the splitting method of \cite[\S13]{base}
to a word with distinct outputs and a scalar position.

Let $F$ be a finite free $R$-module with an automorphism $s$, and use
equivariant maps for the infinite cyclic group acting by that
automorphism and by the actions already specified on $E$ and $R$.
Let $q$ be a positive multiple of three. Fix equivariant maps
$f_1,\ldots,f_q:F\to E$ and $\ell:F\to R$. For
$a\in(\bigwedge^{q+1}F)^{s}$ use the signed sum over permutations
to embed it in $F^{\otimes(q+1)}$, with no factorial denominator.
Apply $f_1\otimes\cdots\otimes f_q\otimes\ell$ to obtain
$Z(a)\in L_q$. Let $\gamma$ be its coefficient of $x^{\otimes q}$
in the residual plane.

\begin{thm}[Simultaneous transport]\label{split}
There is an invariant $a$ with $\gamma\ne0$ if and only if
\[
              (f_1,\ldots,f_q,\ell):F\longrightarrow E^q\oplus R
\]
has an equivariant section. In particular $\operatorname{rank} F$
is at least $8q+1$. If $F$ carries a perfect invariant alternating
form, its rank is at least $16\lceil q/2\rceil+2$.
For $q=3$ the corresponding dimension bounds for abelian sources
are thirteen and seventeen, respectively. Both are sharp for
transport of cohomological invariants.
\end{thm}
\begin{proof}
Fix $a$ with nonzero coefficient. The function of the $q$ rows $f_i$
is multilinear with scalars reduced modulo three and alternating.
Indeed a swap gives the negative of the swapped tensor, and the
tested coefficient is symmetric in these slots. Consequently the
test stays nonzero under every invertible row operation over $R$.

For any of these new tuples, keep the first position in $F$ before
applying its row $f$. The resulting invariant in $F\otimes M$,
$M=E^{\otimes(q-1)}$, is a map $b:M^\vee\to F$. Since the tensor
after applying $f$ has nonzero residual class, there is an integral
invariant functional on $E\otimes M$ pairing to a unit, by the
definition of the radical and scalar extension. Write it as a map
$c:E\to M^\vee$. Then $\operatorname{tr}(fbc)$ is a unit.
By the common residue property in Lemma~\ref{lines} the trace on
$\operatorname{End}_\Gamma(E)$ reduces to eight times the residue
(the two block lengths are one and seven). Hence $fbc$ is a unit
in this local ring. This gives a section for $f$. Keeping the last
slot in $F$ and pairing all other slots with the same kind of
functional shows directly that $\ell$ has a section.

Consider all vectors of residues of $(f_i g)_i$ as $g:E\to F$
ranges over equivariant maps. They span $\F_3^q$. Otherwise a
nonzero linear form killing them lifts to a primitive row, which
can be completed to an invertible row operation. The resulting first
row could not split. Choose $q$ such columns making the residue
matrix invertible. The matrix over $\operatorname{End}_\Gamma(E)$
is then invertible by elimination using unit pivots. This constructs
a simultaneous section on $E^q$. There are no equivariant maps
in either direction between $E$ and $R$, as seen rationally.
The scalar section therefore combines with this one.

Conversely choose a tensor in $L_q$ with nonzero all-$x$ coefficient
using Lemma~\ref{lines} and $3\mid q$. Place its slots and a scalar
generator in the distinct summands by a section, then take their
exterior product, extended linearly. In the signed expansion only
the identity term survives the prescribed maps. This proves
sufficiency.

For $D'=E$ or $R$, extract a maximal direct sum of copies of $D'$
and write the remaining summand as $F'$. Every composite from $D'$
through $F'$ or its dual back to $D'$ is a nonunit, since a unit
would split another copy. Identify $D'$ with its dual by $P$ or
the ordinary scalar form. Adjoint acts trivially on the residue
field. Reduce the corresponding diagonal block of the alternating
form and of its inverse in the residue field. The cross terms
through the complement vanish, so the resulting alternating matrix
is invertible and the multiplicity is even. Apply this first to $E$
and then to $R$ in the remaining decomposition, since no maps join
the two types. For $q=3$ an abelian source has even rank, giving
the two dimension bounds. The products $A^3\times B$ and
$A^4\times B$ attain them with the coordinate projections, using
one scalar coordinate of $H$. The latter lattice has a perfect
alternating form by pairing copies of $E$ hyperbolically with $P$
and using the elliptic form. These examples provide invariant
classes, with no assertion of algebraicity.
\end{proof}

Suppose a degree-four class on an abelian variety over $K$ is
pulled back to $X$ by a homomorphism. Its component in four
degree-one positions, evaluated on one elliptic coordinate, has
exactly the signed expansion above for $q=3$. Thus a nonzero test
requires three direct copies of $E$ in the normalized first
cohomology of the source of the class. For example a lattice
permuted up to unit multiples by an operator of order dividing
nine cannot suffice. Each orbit can be rescaled to a permutation
orbit since $R^\times$ has no nontrivial ninth roots of unity.
Its reduction consists of blocks of lengths one, three or nine
and has no length-seven block.

\section{Fixed curves and residual intersection degrees}\label{curves}
Restriction to the elliptic subvariety gives a single coordinate.
We now combine this coordinate with the invariant pairing. The
result measures a six-position class by a single degree and,
with a choice of two tests on a pair, reads all word lengths.

\subsection{A pair of positions}
Choose an $R$-linear map $\eta:O\to R$ whose reduction takes
$v$ to $1$, where $O,\pi,v$ are as in Lemma~\ref{coord}. Put
\[
 \lambda=\eta\pi,\qquad
 \gamma=\tfrac12(\lambda\otimes\lambda)(C),\qquad
 M=\lambda\otimes\lambda-\gamma P .
\]
Both $\lambda$ and $M$ are fixed by $s^3$, since $s^3$ acts
trivially on $O$. They need not be fixed by $s$.

\begin{lem}[Evaluation on disjoint pairs]\label{equalpair}
The scalar $\gamma$ is a unit and $M$ is perfect. On any
partition of an invariant word of even length into ordered
pairs, evaluation by a product of $P$ and $M$, reduced modulo
three, factors through $V_q$. On the plane a $P$-pair has
value one on unequal letters and zero on equal letters. An
$M$-pair has value $\bar\gamma$ on equal letters and zero on
unequal letters, where $\bar\gamma$ is the reduction of $\gamma$.
\end{lem}
\begin{proof}
By Lemma~\ref{coord}, simultaneous evaluation by $\lambda$ in
every position acts on invariant tensors by a covector
$a:V\to k$ which kills the negative reflection line and is
nonzero on the positive line. Thus $a(x)=a(y)=b\ne0$.
Evaluating on $C$, whose image is $xy+yx$, gives
$\bar\gamma=b^2$. Writing $c=C\lambda$ for contraction of
one position, we have $P(c,-)=\lambda$ and $\lambda(c)=2\gamma$.
Consequently
\[
             M(u,w)=-\gamma P\big(u-\gamma^{-1}\lambda(u)c,w\big).
\]
The map in the first argument is an involution, proving perfection.

For a product of the proposed tests expand every $M$. In each
term contract the $P$-pairs first. This gives an integral
invariant in the remaining positions, to which simultaneous
evaluation by $\lambda$ applies. If none remain, one just
has a scalar. This order of operations is important since
$\lambda$ need not itself be a morphism for $\Gamma$.
The resulting plane form for $M$ is $a\otimes a-\bar\gamma P$,
with $P$ now denoting the plane form. Its entries give the
asserted rule.
\end{proof}

\subsection{Geometric realization and the minimum extension}
Here and below a matching is a tensor product of integral
invariant pairs placed on a partition into pairs, with any
ordering of the factors. A product test on proper blocks means
an intersection with an exterior product of cycles on disjoint
nonempty proper groups of factors covering the six positions.
For this comparison we restrict the functional to pure inputs.

\begin{proof}[Proof of Theorem~\ref{fixedcurve}]
Regard $M$ as a functional on the mixed component of
$H^2((A^2)_{\bar K},R(1))$, extended by zero on the two unmixed
components. Poincar\'e duality gives a fixed class in degree
fourteen with twist seven over $K_3$. By
\cite[Theorem E]{prime} this class is represented by a one-cycle
with $R$ coefficients, since normalized Frobenius now acts by
$s^3$. Reducing the coefficients modulo nine gives the class
of an ordinary cycle modulo nine. By \cite[Lemma 11.4]{base},
using the origin of $A^2$, we can realize this cycle modulo
nine as $f_*[C_0]$ for a smooth pointed curve as in the statement.
The extra digit is useful only in length two below.

The projection formula shows that the degree in the theorem,
reduced modulo three, reads only the component of multidegree
$(1,1,1,1,1,1)$, applying $M$ on the three consecutive pairs.
In particular it vanishes on every other component. This pure
part of a cycle over $K$ is itself algebraic with $R$ coefficients.
Indeed apply the product of the six projectors
$(1-[-1]_j^*)/2$. Six positive odd degrees summing to six
must all be one.

The possible word weights in length six are $0,6,-6$. In a
balanced word there are three copies of $x$, so at least one
pair differs. Lemma~\ref{equalpair} gives zero. On $[x^6]$ the
value is $2\bar\gamma^3\ne0$. This proves that on the plane the
degree test is a nonzero multiple of the functional in the
proof of Theorem~\ref{test}, before the use there of (P1).
In particular it is nonzero on $t\otimes t$, since $t$ maps
to a nonzero multiple of $[xxx]$. By
\cite[Corollary 12.2]{base}, a unit degree implies (P2).
Conversely a cycle with $R$ coefficients representing
$t\otimes t$ gives a unit degree, so at least one ordinary
cycle in the combination does also.

Over $K_3$, the same prime-order theorem represents $t\otimes t$
with $R$ coefficients irrespective of (P2). Pushing the cycle
to $K$ gives the class $3(t\otimes t)$ since the original
tensor is fixed over $K$. Its degree against the curve cube
is three times a unit in $R$. Hence $3R\subset I_f$, proving
the exact alternative even if the test never gives a unit.

Finally consider a product test on proper blocks over an
extension of degree $d$ prime to three. A block contributing
to the pure component has even length by cohomological degree,
so all lengths are two or four. Since $\langle s^d\rangle
=\Gamma$, the dual tensors of the blocks identified via $P$
have weights zero by Lemma~\ref{lines}. Hence their product
defines a functional represented by a balanced vector in $V_6$.
The same holds for sums of these tests. The balanced subspace
is nondegenerate and spanned by matchings as in the proof of
Theorem~\ref{test}. A functional of this form vanishing on the
matchings vanishes on every pure invariant. This proves
minimality in the stated class of tests.
\end{proof}

The construction gives further restrictions on a search for
cycles. For instance a divisor over $K_3$ can yield a cycle
over $K$ by taking the product of its three conjugates.
Such a product cannot give a unit in this test, even when the
divisor involves all six factors.

\begin{prop}[Products and conjugates]\label{normfail}
The degree modulo three of Theorem~\ref{fixedcurve} vanishes on
products of cycles of positive codimension over $K$, on traces
from $K_3$, and on any class whose base change is the product
of a divisor on $(A^6)_{K_3}$ and its two conjugates.
\end{prop}
\begin{proof}
For a product over $K$ the component in six degree-one
positions is a sum over disjoint allocations of the positions
to the positive-degree factors. Each factor has two or four
positions. Both lengths have only balanced words. For a trace,
pairing its pure component with any invariant tensor multiplies
the pairing by three. Thus it maps to zero in $V_6$.
For the last assertion, label the three conjugates cyclically,
even if their classes coincide. In the pure component allocate
two positions to each label. Frobenius shifts the labels, and
the action on allocations is free since the assigned pairs are
nonempty and disjoint. Each orbit sum is a trace. There is no
extra sign in rotating the three divisors of degree two.
\end{proof}

\subsection{Recovering all residual dimensions}
The same geometric input works at every length. We describe
the measurements without presupposing the group of algebraic
words or knowing generators for the Chow groups.

\begin{thm}[One curve for all lengths]\label{allcurves}
Write $f=(f_1,f_2)$ for the map constructed in the proof of
Theorem~\ref{fixedcurve}. There are homomorphisms $g:A_{K_3}
\to A_{K_3}$ and $g_1,g_2:A_{K_3}\to B_{K_3}$ such that the
four maps on $C_0$
\[
   (f_1,f_2),\quad(f_1,g f_2),\quad
   (f_1,g_1 f_2),\quad(f_1,g_2 f_2)
\]
have the following property.
For even $q>0$ take all cycles of codimension $q/2$ on $A^q$
as columns. For odd $q>0$ use codimension $(q+1)/2$ on
$A^q\times B$. In both cases take as rows all partitions into
pairs with a choice of one of the two appropriate curve maps
on each pair. The entry is the degree over $K_3$ of pullback
to the product of the chosen curves, reduced modulo three.
The rank over $\F_3$ is
\[
    \begin{cases}
       \dim_k\Acal_q & q\text{ even},\\
       2\dim_k\Acal_q & q\text{ odd}.
    \end{cases}
\]
Under \textup{(P1)} these are $u_q$ and $2u_q$ respectively
in the notation of Corollary~\ref{density}.
\end{thm}
\begin{proof}
Choose an $R$-basis $\alpha_1,\alpha_2$ of $H^\vee$. By the
perfection in Lemma~\ref{equalpair} there are unique maps
$G:E\to E$ and $G_i:H\to E$ satisfying
\[
 M(u,Gw)=P(u,w),\qquad
 M(u,G_i z)=\lambda(u)\alpha_i(z).
\]
Uniqueness makes them equivariant for normalized Frobenius
over $K_3$, since all forms in these identities are fixed
there. The normalizing scalar is the same on both first
cohomology groups. By the integral homomorphism theorem of
Tate \cite{tate}, in the contravariant convention on $H^1$,
these are pullbacks by homomorphisms with $R$ coefficients.
Reducing the coefficients modulo three gives ordinary
homomorphisms $g,g_1,g_2$ inducing the indicated maps modulo
three. By functoriality the four tests on the same curve thus
realize $M,P,\lambda\otimes\alpha_1,\lambda\otimes\alpha_2$
modulo three. Their unmixed components remain zero since each
postcomposition acts separately on the second factor.
As before only the pure
component contributes and it is cut out algebraically by
the negative projectors. Reordering the positions introduces
at most a common sign for each row, which does not affect rank.
The odd version of Lemma~\ref{equalpair} follows by evaluating
the $H$ coordinate first, contracting $P$-pairs after expansion,
and applying Lemma~\ref{coord} to all remaining $E$ positions.

Extend scalars to $k$, which preserves rank. In a basis of $V$
consisting of a positive and a negative reflection vector,
$a\otimes a$ reads the positive-positive coordinate up to
a unit. It is available as $M+\bar\gamma P$. The two lines
are orthogonal and nondegenerate. Subtracting a multiple of
$a\otimes a$ from $P$ therefore reads the negative-negative
coordinate up to a unit. Each reflection-invariant tensor is
supported on patterns with an even number of negative positions.
Pair the negative positions among themselves, and likewise
the positive positions, leaving one positive position for $B$
if $q$ is odd. Expanding the resulting product of pair forms
in the chosen tests reads every such coordinate. Restriction
of these coordinate functionals separates the subspace $V_q$,
also with the auxiliary $H$ factor.

For even length the column span before these separating tests
is precisely $\Acal_q$. For odd length it is
$\Acal_q\otimes_k(H\otimes_R k)$, since the integral matrix
units on $H$ act algebraically by Tate's theorem as in
Lemma~\ref{operations}, independently of (P1). This proves
the rank formula. Under (P1) Corollary~\ref{density} identifies
the resulting dimensions with the exact restriction sizes.
\end{proof}

The matrix has finitely many rows in each length. No finite
spanning list of algebraic columns is assumed. A set of explicit
cycles gives a lower bound for the rank, and a failure to find
enough columns does not give an upper bound.

Under (P1) the source curve can even be chosen over $K$.
Indeed represent $P$ by a pointed curve modulo nine over $K$,
then postcompose its second map over $K_3$ using the unique
endomorphism of $E$ that changes $P$ to $M$ in the second
argument. Tate's theorem permits this prescription modulo nine.
Minimality in Theorem~\ref{fixedcurve} concerns the field of
the test maps, not the abstract source curve.

\subsection{A test on the cube of the fourfold}
We can replace two degree-one positions by a middle cohomology
class on a single fourfold. This uses more geometry than the
fixed-curve construction, but reduces the dimension of the
ambient variety on which a witness must be found.

\begin{cor}[A fixed surface class]\label{surfcube}
Assume \textup{(P1)}. There is an ordinary two-cycle $S$ on
$A_{K_3}$ such that the ideal of $R$ generated by
\[
   \deg\big(Z_{K_3}\cdot S^{\boxtimes3}\big),
        \qquad Z\in\mathrm{CH}^6(A^3),
\]
is $R$ if \textup{(P2)} holds and $3R$ otherwise.
The cycle $S$ need not be effective or irreducible.
\end{cor}
\begin{proof}
In normalized cohomology take the equivariant maps
$F_4:E^{\otimes2}\to\bigwedge^4 E$ and
$D_4:\bigwedge^4 E\to E^{\otimes2}$ of
\cite[Lemma 12.3]{base}, denoted there by $F,D$.
They are inverse modulo relative transfers, and $D_4$
extended by zero in other degrees preserves algebraicity
under (P1). The linear form $M D_4$ is fixed by $s^3$.
The middle pairing is perfect, so over $K_3$ its dual class
is represented by a two-cycle with $R$ coefficients by
\cite[Theorem E]{prime}. Choose an ordinary two-cycle $S$
representing this class modulo three.

The resulting intersection degree modulo three is evaluation
by $M^{\otimes3}$ after $D_4^{\otimes3}$. This is a nonzero
multiple of the single-residue test in
\cite[Theorem 12.4]{base} by Lemma~\ref{equalpair} and the
proof of Theorem~\ref{fixedcurve}. Hence a unit occurs exactly
under (P2). For the lower inclusion, the $K$-invariant
$F_4^{\otimes3}(t\otimes t)$ pairs to a unit with the cube
of $S$. Indeed applying $D_4^{\otimes3}$ returns $t\otimes t$
modulo transfers, which vanish in the trace quotient. Represent
the invariant over $K_3$ by the prime-order theorem and push
to $K$. As in the proof of Theorem~\ref{fixedcurve} this
supplies three times a unit in the ideal.
\end{proof}

\subsection{The degree ideals of a single map}
Keeping the curve and allowing four maps recovers every
dimension. We finish by determining the information retained
when only the original map $f$ is used. Let $I_f(m)$ be the
ideal of $R$ generated by the degrees of pullbacks along
$f^{\times m}$ of the base changes of cycles in
$\mathrm{CH}^m(A^{2m})$, so $I_f(3)=I_f$.

\begin{thm}[All powers of the test map]\label{idealprofile}
Choose $f$ as in the proof of Theorem~\ref{fixedcurve}, including
the prescription modulo nine. Assume \textup{(P1)} and put
$d_h=3h/\gcd(2,h)$ if $h>0$, and $d_0=0$. For every $m\ge1$,
\[
 I_f(m)=
 \begin{cases}
 R & m\ \text{even},\\
 R & m\ \text{odd},\ d_h\ \text{odd and }d_h\le m,\\
 3R & \text{otherwise}.
 \end{cases}
\]
In particular each of $m=3,5,7$ gives the same unit test
for \textup{(P2)}. The ideals cannot distinguish $h=0$ from
a positive multiple of four.
\end{thm}
\begin{proof}
The negative projectors again isolate the pure part of every
input. By Theorem~\ref{plane} each allowed word line occurs
individually in its algebraic span over $k$. By
Lemma~\ref{equalpair}, a word sum evaluates to $2\bar\gamma^m$
if every consecutive pair is equal, and to zero otherwise.
With $j$ pairs of $yy$ and $m-j$ pairs of $xx$ the weight is
$2(m-2j)$. For even $m$ choose $j=m/2$. For odd $m$ the
absolute values of $m-2j$ run through the odd integers from
one to $m$. If $h=0$ none gives weight zero. If $h>0$ one of
these integers must be divisible by $d_h$, giving precisely
the stated condition. Nonzero evaluation on the span is
equivalent to nonzero evaluation on some original column.

For odd $m\ge3$ the ambient invariant space always contains
an all-equal-pair word sum of weight six, by taking
$j=(m-3)/2$ in Lemma~\ref{lines}. Some integral invariant
therefore gives a unit under the test. As in
Theorem~\ref{fixedcurve}, represent this invariant over $K_3$
and trace to $K$ to obtain three times a unit. For $m=1$ the
algebraic divisor $C$ itself gives
$M(C)=2\gamma-8\gamma=-6\gamma$ modulo nine, of valuation
exactly one. This proves the lower inclusion in all cases.
The only possible odd positive $d_h$ below nine is three,
corresponding to $h=1,2$. Theorem~\ref{test} gives the last
unit criterion.
\end{proof}

\section{Limitations and open problems}
The subgroup and the two-site test describe algebraic images
after reduction. Deciding the test requires information about
actual correspondences. For example, the residue calculation
on the cube of \cite[Theorem 12.4]{base} and the plane calculation
lead to the same unresolved existence problem. A construction
of one pure mixed class whose triple coefficient has nonzero
square modulo three would settle the stronger assertion by
Lemma~\ref{triple}. A class in the radical alone is insufficient.

\paragraph{The odd test.}
Does $e_-U_1(A^3\times B)$ vanish for every normalized fourfold
above? Equivalently, can one obtain a nonzero triple in the
trace quotient using algebraic classes over $K$? This is a
question in dimension thirteen. Vanishing for threefolds would
require an additional reduction to apply here.

\paragraph{The parity question.}
Can $h=2$ occur for such a pair of varieties under (P1)?
An affirmative answer would separate pure powers from products
with a scalar elliptic curve. Even tensor words alone cannot
rule this out, as the two invariant theories for $h=1,2$
coincide in all even lengths.

\section*{Code and reproducibility}
The accompanying \path{code/check_words.py} checks the two tables
of multipliers for triples and counts the words meeting the necessary
weight conditions of Section~\ref{ell} for odd lengths through eleven.
It uses only Python's standard library. The output is recorded in
\path{code/check_words.txt}. The counts concern possible weight
patterns and provide no existence test for an algebraic cycle.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908737}{10.5281/zenodo.25908737}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}